\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\I}{\mathcal I}
\newcommand{\B}{\mathcal B}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}

\newcommand{\eps}{\varepsilon}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\T}{\mathcal T}

\allowdisplaybreaks[1]
\date{}
\title[Moving divisor cutoffs on shifted primes]{Moving divisor cutoffs on shifted primes\\ at the square-root scale}
\hypersetup{pdftitle={Moving divisor cutoffs on shifted primes at the square-root scale},pdfauthor={Rui Hao}}
\author{Rui Hao}
\dedicatory{\upshape This is the nineteenth paper in the series \emph{Complex Geometry of Integers}.}
\subjclass[2020]{Primary 11N35. Secondary 11N36, 11N37, 11N13}
\keywords{Shifted primes, truncated divisor sums, M\"obius function, sieve weights, prime pairs}
\begin{document}
\begin{abstract}
We average a logarithmically weighted M\"obius divisor sum with cutoff
$\sqrt n$ over squarefree integers $n\equiv1\bmod 6$ for which $n-2$ is
prime. With the weight normalized to be one on primes, the main term
is twice the Hardy--Littlewood integral for pairs at distance two.
The relative error is $O((\log X)^{-\sigma})$ for every
$0<\sigma<3/2-\sqrt2$. For the squared logarithmic kernel we
also determine a negative secondary term. We prove uniform first and second absolute
moment bounds for changes in the cutoff exponent and for the
contribution of integers with a small prime factor. The proof uses
a sieve for the largest prime factor and a Fourier estimate for
finite differences in a second prime variable. At the exact cutoff,
complementary divisors give a signed decomposition of the prime-pair
count with contributions from even numbers of prime factors.
For fixed positive constants $\delta,c$ and all large $X$, there
are at least $cX/(\log X)^2$ composite $n$ in the sample with
least prime factor above $X^\delta$ for which the second weight
exceeds the first by at least $c$.
\end{abstract}
\maketitle

\section{Introduction}

For $n>1$, $2/5\le b\le1/2$ and $j=1,2$, define
\begin{equation}\label{weight}
 W_{j,b}(n)=\sum_{d\mid n}\mu(d)
     \left(1-\frac{\log d}{b\log n}\right)_+^j,
 \qquad y_+=\max(y,0).
\end{equation}
Write $K_b=W_{1,b}$, $V_b=W_{2,b}$ and $K=K_{1/2}$, $V=V_{1/2}$.
The square in the definition of $V_b$ acts on the kernel.
Both weights equal one on primes. For the standard truncation
$\Lambda_R(n)=\sum_{d\mid n,\,d\le R}\mu(d)\log(R/d)$, one has
$K_b(n)=\Lambda_{n^b}(n)/(b\log n)$.

Let $X$ be a large integer and $L=\log X$. We use the two sets
\begin{align*}
 \I_X&=\{n\in\N:X/2<n-1<X,\ n\equiv1\bmod 6,\ \mu^2(n)=1\},\\
 \B_X&=\{n\in\I_X:n-2\text{ is prime}\}.
\end{align*}
The normalization is
\begin{equation}\label{H}
 C_2=\prod_{p>2}\left(1-\frac1{(p-1)^2}\right),\qquad
 H=2C_2\int_{X/2}^X\frac{\dd t}{\log(t-1)\log(t+1)}
       \sim\frac{C_2X}{L^2},
\end{equation}
where $p$ always denotes a prime. This is the integral predicted
for twin primes in the indicated interval by Hardy and Littlewood
\cite{HL}. It serves here as an explicit scale.

For the second weight put
\[
 \begin{aligned}
 J&=\int_{X/2}^X\frac{\dd t}{\log(t-1)\log^2(t+1)}
 \sim\frac{H}{2C_2L},\\
 \kappa&=4C_2\left(\sum_{p\ge5}\frac{\log p}{p(p-1)(p-2)}
     -\gamma-\log 2-\frac{\log 3}{2}\right),
 \end{aligned}
\]
where $\gamma$ is Euler's constant. We have $\kappa<0$ since the
sum is at most $\sum_{n\ge5}1/((n-1)(n-2))=1/3$.

\begin{theorem}\label{main}
Uniformly for $2/5\le b\le1/2$ and any fixed
$0<\sigma<3/2-\sqrt2$,
\begin{equation}\label{average}
 \begin{aligned}
 \sum_{n\in\B_X}K_b(n)&=\frac{H}{b}+O_\sigma(H L^{-\sigma}),\\
 \sum_{n\in\B_X}V_b(n)&=\frac{2H}{b}+\frac{\kappa J}{b^2}
                 +O_\sigma(HL^{-1-\sigma}).
 \end{aligned}
\end{equation}
In particular the two main terms at $b=1/2$ are $2H$ and $4H$.
\end{theorem}

The exact cutoff is useful because the transformation $d\mapsto n/d$
reflects the normalized logarithm of a divisor about $1/2$.
Section~\ref{twins} gives the resulting decomposition. In particular
$K$ vanishes on squarefree integers with an odd number of at least
three prime factors. The kernel $K$ takes both signs on the
simplices of composite factor proportions. The theorem leaves open a positive lower bound for
the number of twin primes.

The main estimate concerns absolute values. For an integer $n>1$,
write $P^-(n)$ and $P^+(n)$ for its least and greatest prime factors
and $\omega(n)$ for the number of distinct prime factors. Set
$\mathcal A_1=\I_X$, $\mathcal A_2=\B_X$, $B_h=X/L^h$.

\begin{theorem}\label{continuity}
Fix $0<\sigma_1<3/2-\sqrt2$ and $0<\sigma_2<1$.
There is a $\rho>1$ such that, for $h,j,m\in\{1,2\}$,
$2/5\le b,b'\le1/2$, $L^{-1}\le u\le1$ and
$L^{-1}\le t\le1$ with $|b-b'|\le t$,
\begin{align}
 \frac1{B_h}\sum_{\substack{n\in\mathcal A_h\\P^-(n)\le X^u}}
   \rho^{\omega(n)}|W_{j,b}(n)|^m
   &\ll u^{\sigma_m},\label{small}\\
 \frac1{B_h}\sum_{n\in\mathcal A_h}
   \rho^{\omega(n)}|W_{j,b}(n)-W_{j,b'}(n)|^m
   &\ll t^{\sigma_m}.\label{change}
\end{align}
The implied constants depend only on $\sigma_1,\sigma_2$.
For $j=2$ the right side of \eqref{change} can be replaced by
$|b-b'|^m$.
\end{theorem}

At $u=1$ the first estimate bounds the entire absolute moment.
The factor $\rho^{\omega(n)}$ gives a geometric bound for the tail
in the number of prime factors. In the second estimate the absolute
value is taken separately for each $n$, after summation over its
divisors. This permits a change of cutoff on arbitrary subsets.

Goldston and Y{\i}ld{\i}r{\i}m \cite[Theorem~1.4]{GY} evaluated
mixed correlations involving $\Lambda_R$ and the von Mangoldt
function. For a pair of distinct shifts the range obtained there
with the classical level of distribution includes fixed powers
$R=X^{1/2-\eps}$. Granville, Koukoulopoulos and Maynard
\cite[Theorems~1.3 and~1.4]{GKM} studied even moments of smoothed
M\"obius divisor sums and the contribution of small prime factors
in averages over integers. The occurrence of divisors of shifted
primes in intervals is studied in \cite{Kou}. Here the cutoff
depends on the integer itself, and we keep the primality condition
on the shift in the absolute estimates. The moving cutoff reaches
$\sqrt n$ using the usual Bombieri--Vinogradov theorem only up to
$X^{1/2}L^{-B}$.

We first prove Theorem~\ref{continuity}. The largest prime factor
supplies a long sieving interval. Grouping subsets of the other prime
factors by their largest member then turns the remaining sum into
an integral over translations. The Fourier estimate for this
integral produces the exponent $3/2-\sqrt2$. We give the mean value
calculation in Section~\ref{mean}. Section~\ref{simplex} computes
the second moments on the integer set $\I_X$ by an exact integral
identity on simplices.

\section{Two prime variables}\label{sieve}

We use the classical prime number theorem with error
$O(x\exp(-c\sqrt{\log x}))$, its M\"obius form, Mertens' estimates
and the upper-bound sieve. We give the details of the uniform sieve
bound needed here. Put
\[
  R(a)=\prod_{\substack{p\mid a\\p>2}}\frac{p-1}{p-2}.
\]

\begin{lemma}\label{two}
Let $a$ be a positive integer and let $q$ run over primes in an
interval of length $Y\ge3$ in the positive real axis. For $h=2$
require also that $aq-2$ be prime. The number of admissible $q$ is
$\ll R(a)Y/(\log Y)^h$ for $h=1,2$, with an absolute constant.
\end{lemma}
\begin{proof}
For odd $p$ the excluded classes for a variable $q$ are $0$, and
also $2/a$ when $h=2$ and $p\nmid a$. Write $\nu_p$ for their number.
Sieve by $3\le p\le z=Y^\epsilon$ with a sufficiently small absolute
$\epsilon>0$. The possible exceptions where one of the prime values
is at most $z$ contribute $O(z)$.
For completeness, the Selberg upper-bound sieve
with squarefree support $d\le D=Y^{1/8}$
on these primes gives
\[
 \ll \frac{Y}{G(D)}+
      \sum_{d,e\le D}3^{\omega(d)+\omega(e)}2^{\omega([d,e])},
 \quad
 G(D)=\sum_{\substack{d\le D\\p\mid d\Rightarrow 3\le p\le z}}
             \mu^2(d)\prod_{p\mid d}\frac{\nu_p}{p-\nu_p}.
\]
On the indicated support let $h_0,g_0$ be
multiplicative with $h_0(p)=\nu_p/p$ and $g_0(p)=\nu_p/(p-\nu_p)$.
Choose $\lambda_d$ by triangular inversion from
$\sum_{l\mid d,\,d\le D}\lambda_d h_0(d)=\mu(l)g_0(l)/G(D)$.
This gives $\lambda_1=1$ and
$|\lambda_d|\le g_0(d)/h_0(d)\le3^{\omega(d)}$.
For each integer, square the sum of $\lambda_d$ over those $d$
for which the integer occupies excluded classes at every $p\mid d$.
This majorizes the indicator of avoiding all exclusions.
The remainder at modulus $[d,e]$ is at most $2^{\omega([d,e])}$
by the Chinese remainder theorem. The main quadratic form is
\[
 \sum_{d,e}\lambda_d\lambda_e h_0([d,e])
 =\sum_l\frac1{g_0(l)}
    \left(\sum_{l\mid d}\lambda_d h_0(d)\right)^2
 =\frac1{G(D)}
\]
by $\sum_{l\mid a}1/g_0(l)=1/h_0(a)$.
The double sum is $O(D^2(1+\log D)^{10})$ by the elementary divisor
bound $\sum_{n\le x}a^{\omega(n)}\ll_a x(1+\log x)^{a-1}$
for positive integers $a$, obtained by comparison with the
$a$-fold divisor function.
In the unrestricted Euler product defining $G(\infty)$ the
weighted mean of $\log d$ is $\sum_{3\le p\le z}\nu_p\log p/p
\le 2\log z+O(1)$. Thus $G(D)\ge G(\infty)/2$ for small enough
$\epsilon$ and large $Y$. Finally
$\prod_{3\le p\le z}(1-\nu_p/p)\ll R(a)(\log z)^{-h}$,
as required.
\end{proof}

We use $v_p=(\log p)/L$ and $U=(\log n)/L$. For a set $S$ of
prime factors put $v_S=\sum_{p\in S}v_p$. If $q=P^+(n)$ and
$k=\omega(n)\ge j+2$, let $\mathcal P$ be the remaining prime factors
of the squarefree integer $n$. Complementing the subsets containing
$q$ and cancelling a polynomial gives
\begin{equation}\label{comp}
 (bU)^jW_{j,b}(n)=\sum_{S\subseteq\mathcal P}(-1)^{|S|}
 \big\{(-1)^{j+1}(v_S-bU)_+^j+
       (-1)^k(v_S-(1-b)U)_+^j\big\}.
\end{equation}
Indeed $(bU-v)_+^j=(bU-v)^j+(-1)^{j+1}(v-bU)_+^j$,
and the alternating sum of the first polynomial vanishes since
$|\mathcal P|>j$.

Choose a compactly supported function $G_j(v)$ equal to $v_+^j$
on $[-2,2]$ by multiplying by a smooth cutoff. For squarefree $d$
write
\[
 D_dG(v)=\sum_{a\mid d}\mu(a)G(v+(\log a)/L).
\]
Group the nonempty subsets in \eqref{comp} by $r=\max S$.
Any contributing $r$ has $v_r>1/(4k)$, since $v_S\ge(2/5)U$
and $U=1+O(1/L)$. Put $d=\prod_{p\mid n,\,p<r}p$ and
$e=\prod_{p\mid n,\,r<p<q}p$. Thus $n=derq$. Up to the signs
and the common denominator in \eqref{comp} the two terms for this
$r$ are
\begin{equation}\label{group}
 D_dG_j(v_r-bU),\qquad D_dG_j(v_r-(1-b)U).
\end{equation}
Here $r$ may lie anywhere below $q$ in the ordered factorization.

\begin{lemma}\label{reduce}
Fix $h,j,m\in\{1,2\}$, $4\le k\le40\log L$ and a dyadic
$\delta=2^{-l}$ with $l\ge0$, $\delta\ge1/L$.
Restrict to $n\in\mathcal A_h$ with $\omega(n)=k$ and
$\delta/2<v_{P^-(n)}\le\delta$. Let $Z(n)$ be either
$W_{j,b}(n)$ or $W_{j,b}(n)-W_{j,b'}(n)$ as in
Theorem~\ref{continuity}. In the first case put $t=1$.
Then
\begin{equation}\label{reduceeq}
 B_h^{-1}\sum_n|Z(n)|^m
 \ll k^{m+2}\sup_{G}\sum_{d,e}^{*}
       \frac{R(de)}{de}\norm{D_dG}_{L^2(\R)}^m+L^{-40}.
\end{equation}
The star requires $d,e$ coprime and squarefree, $de\le X$,
$\omega(d)+\omega(e)=k-2$, all primes of $d$ greater than
$X^{\delta/2}$, and all primes of $e$ greater than $X^{1/(4k)}$.
If $\delta<1/(4k)$, at least one prime factor of $d$ lies in
$(X^{\delta/2},X^\delta]$. The supremum runs over $G=tG_j$
and $G=G_j(\cdot+s)-G_j$ with $|s|\le t$.
\end{lemma}

\begin{proof}
Divide the interval of $\log n$ into $O(L^{100})$ equal pieces
of length $\asymp L^{-100}$. Within one piece freeze $U$ at a
value $U_0$ from the piece. The functions in \eqref{group} are
Lipschitz with constants $O(2^k)$ and $U_0$ is bounded away from
zero. The error per integer in the weight is $O(k2^k L^{-100})$.
Even for the second moment the total normalized error is
$O(L^{-40})$ by $k\le40\log L$ and
$\sum_{n\le X}4^{\omega(n)}\ll XL^3$. Retain all $r$ with
$v_r>1/(4k)$ before making this replacement.

For a difference of weights, changes of $(bU_0)^{-j}$ cost a
factor $O(t)$. The shifts change by at most $t$ because $U_0\le1$.
Thus we have a bounded number of expressions per $r$ of the form
$D_dG(v_r-\lambda)$, with $G$ as stated. In each expression $G$
and $\lambda$ are fixed throughout the piece. Taking the $m$th
power costs a factor $O(k^{m-1})$ in front of the sum of $m$th
powers.

Fix $d,e,r$ with some admissible $q$ in this piece. The full
interval for $q$ has length $Y\asymp XL^{-100}/(der)$.
Since $q\ge n^{1/k}$ we have $\log Y\ge L/(5k)$ for all sufficiently
large $X$, uniformly in the indicated range of $k$.
Lemma~\ref{two} gives at most
\[
 \ll k^h B_h L^{-100}\frac{R(de)}{der}
\]
choices, since $R(r)\le2$. The full interval can be used even when
the ordering or the least prime condition cuts it short.
After this upper bound we may enlarge the ranges of the positive
sums, leaving just the starred restrictions and
$X^{1/(4k)}<r\le X$. In particular if $\delta<1/(4k)$ then the
least prime factor is necessarily in $d$.

Write $f(y)=|D_dG(y-\lambda)|^m$. Its supremum and total variation
on $[0,1]$ are $O(2^{mk})$. By the prime number theorem and
partial summation,
\[
 \sum_{\substack{X^{1/(4k)}<r\le X\\ r\ {\rm prime}}}\frac{f(v_r)}{r}
 =\int_{1/(4k)}^1 f(y)\frac{\dd y}{y}
    +O\left(2^{mk}L^2\exp(-c\sqrt{L/k})\right).
\]
The reciprocal prime sum on each subinterval has error $O(L^2\exp(-c\sqrt{L/k}))$, which can be integrated
against $\dd f$. The errors are negligible even after summing over
$d,e$, since $\sum_{d,e\le X}R(de)/(de)\le
(\sum_{a\le X}R(a)/a)^2\ll L^2$ by the Euler product and
$2^{mk}$ is at most a fixed power of $L$. The integral is at most
$4k\norm{D_dG}_2^m$ by Cauchy--Schwarz when $m=1$ and directly
when $m=2$. Summing the pieces costs $O(1)$ after including
$L^{-100}$. This proves \eqref{reduceeq}.
\end{proof}

\section{Fourier estimates and the two tails}

Use $\widehat G(\xi)=\int_{\R}G(v)\exp(-\ii\xi v)\,\dd v$.
For the functions of Lemma~\ref{reduce} we have
\begin{equation}\label{hat}
 |\widehat G(\xi)|\ll(1+|\xi|)^{-2}\min(1,t(1+|\xi|)).
\end{equation}
The distributional second derivative of $G_j$ is a finite measure.
For the translated difference use in addition
$|\exp(\ii s\xi)-1|\le\min(2,t|\xi|)$.

\begin{lemma}\label{euler}
For fixed $c>0$ and all real $\xi$,
\[
 E_c(\xi)=\prod_{p\le X}
 \left(1+\frac{cR(p)}{p}|1-\exp(\ii\xi v_p)|^2\right)
 \ll_c (1+|\xi|)^{2c}.
\]
\end{lemma}
\begin{proof}
Since $R(p)=1+O(1/p)$, it suffices to bound
$\sum_{p\le X}(1-\cos(y\log p))/p$ by
$\log(1+|\xi|)+O(1)$, where $y=|\xi|/L$.
Write $A(v)=\sum_{p\le \exp v}1/p$.
The classical prime number theorem gives
$A(v)=\log v+C+O(\exp(-c_0\sqrt v))$ for $v\ge1$.
For $0\le y\le1$, partial summation thus gives
\[
 \sum_{p\le X}\frac{1-\cos(y\log p)}p
 =\int_1^L(1-\cos(yv))\frac{\dd v}{v}+O(1)
 \le\log(1+yL)+O(1).
\]
Split at $yv=1$ and integrate the oscillatory part by parts.

For $y>1$ put $V_0=C_0\log^2(2+y)$ with a sufficiently large
absolute $C_0$. Up to $\min(V_0,L)$ use $1-\cos(yv)\le2$.
Beyond $V_0$ partial summation gives an error
$O(1+y\int_{V_0}^\infty\exp(-c_0\sqrt v)\,\dd v)=O(1)$, and
the cosine integral is bounded. The sum is at most
$\log L+\log V_0+O(1)$, also valid for $L\le V_0$.
Since $V_0\ll y$, this suffices. Taking logarithms of $E_c$
now gives the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{continuity}]
First take the ranges of Lemma~\ref{reduce}. For $1/2<c<3/2$
we claim
\begin{equation}\label{cestimate}
 \sum_{d,e}^*\frac{R(de)c^{\omega(d)+\omega(e)}}{de}
                 \norm{D_dG}_2^2
 \ll_c k^{O(1)}\min(\delta,t)^{3-2c}.
\end{equation}
All terms are nonnegative. We may drop the coprimality restriction
after writing $R(de)=R(d)R(e)$, and also drop the length and factor
count restrictions while keeping all individual primes at most $X$.
The $e$ sum contributes $O_c(k^c)$ by Mertens' theorem.
For $d$, Plancherel gives the multiplier
$\prod_{p\mid d}|1-\exp(\ii\xi v_p)|^2$ inside the squared norm.
Summing over squarefree $d$ gives at most $E_c(\xi)$.
If $\delta<1/(4k)$, mark a prime of $d$ in the required interval
and sum the other primes freely. This bounds the product sum by
\[
 E_c(\xi)\sum_{X^{\delta/2}<p\le X^\delta}
       \frac{cR(p)}p|1-\exp(\ii\xi v_p)|^2
 \ll_c E_c(\xi)\min(1,\delta^2|\xi|^2)
\]
since the reciprocal prime sum on this interval is bounded.

For $0<w\le1$ we have
\[
 \int_\R (1+|\xi|)^{2c-4}\min(1,w^2(1+|\xi|)^2)\,\dd\xi
        \ll_c w^{3-2c}.
\]
This follows by splitting at $1/w$. Apply \eqref{hat} and
Lemma~\ref{euler} with $w=\min(\delta,t)$, using the marked prime
when $\delta<t$. If $\delta\ge1/(4k)$, use $w=t$ and pay at most
$(4k)^{3-2c}$ in changing $t^{3-2c}$ to
$\min(\delta,t)^{3-2c}$. This proves \eqref{cestimate}.

For $m=2$ take $1<c<(3-\sigma_2)/2$. The fixed number of factors
in the starred sum makes its contribution to \eqref{reduceeq}
\[
 \ll_c k^{O(1)} c^{-(k-2)}\min(\delta,t)^{3-2c}.
\]
For the small prime estimate take $t=1$ and sum over
$\delta\le2u$. For the change estimate sum over all dyadic
$\delta\le1$, at a cost $O_c(t^{3-2c}(1+\log(1/t)))$.
This is $O_{\sigma_2}(t^{\sigma_2})$ for a fixed suitable choice of $c$.

For $m=1$ take $c=1/\sqrt2$ and choose $a>1/c$ so close to $1/c$
that $\eta=(3-2c-a)/2>\sigma_1$. Mertens' theorem gives
\[
 \sum_{d,e}^*\frac{R(de)a^{\omega(d)+\omega(e)}}{de}
     \ll_a k^a\delta^{-a}.
\]
Cauchy--Schwarz with this estimate and \eqref{cestimate} bounds
the main term of \eqref{reduceeq} by
\[
 \ll k^{O(1)}(ac)^{-(k-2)/2}\delta^{-a/2}
                \min(\delta,t)^{(3-2c)/2}.
\]
At $t=1$ the dyadic sum over $\delta\le2u$ is $O(u^\eta)$ apart
from the $k$ factor. For the moving cutoff the two geometric sums
on either side of $\delta=t$ give $O(t^\eta)$.
Choose $1<\rho\le\sqrt2$ strictly smaller than both the value of
$c$ used for $m=2$ and the value of $\sqrt{ac}$ used for $m=1$.
The sums over $k$ then converge with the factor $\rho^k$ included.
The $L^{-40}$ errors in \eqref{reduceeq} contribute $O(L^{-10})$
in total. Every relevant dyadic interval has $\delta\ge1/L$
because $P^-(n)\ge5$.

For $k>40\log L$ the normalized contribution for either moment is
\[
 \ll B_h^{-1}(\rho/2)^{40\log L}\sum_{n\le X}8^{\omega(n)}
 \ll L^{9-20\log2}\ll L^{-4}.
\]
For $k=1$ the difference is zero and only $u>1/2$ can contribute
in \eqref{small}. Lemma~\ref{two} suffices in this case.
For $k=2,3$ pair subsets differing by the least prime. The uniform
Lipschitz bound for the kernels gives $|W_{j,b}|\ll\delta$ in the
dyadic interval for that prime. The pointwise difference is
$O(\min(\delta,t))$ by Lipschitz dependence on $b$.
Fixing the $k-1$ smallest factors, the greatest lies in a range
of length comparable to $X$ divided by their product, with
logarithmic length parameter $\gg L$ since $q\ge n^{1/k}$.
By Lemma~\ref{two} and Mertens' theorem the normalized number of
such integers is $O(1+\log(1/\delta))$. The least factor costs
a bounded reciprocal sum, and a possible second factor has
$v_p>\delta/2$. Thus these dyadic sums are bounded by
$O(u^m(1+\log(1/u)))$ and $O(t^m(1+\log^2(1/t)))$, respectively.
This completes \eqref{small} and \eqref{change}.

Finally, direct differentiation including the breakpoints gives
\[
 \frac{\partial V_b(n)}{\partial b}=\frac{2}{b}(K_b(n)-V_b(n)).
\]
Integrate in $b$ and use H\"older's inequality together with
\eqref{small} at $u=1$ to obtain the last assertion.
\end{proof}

\section{The mean up to the square-root cutoff}\label{mean}

We record the part of the prime distribution theorem used here.
Let
\[
 E(r)=\max_{(a,r)=1}\sup_{2\le y\le X}
 \left|\pi(y;r,a)-\frac1{\varphi(r)}\int_2^y\frac{\dd t}{\log t}\right|,
\]
where $\pi(y;r,a)$ counts primes up to $y$ congruent to $a$ modulo
$r$. For every $A>0$ the Bombieri--Vinogradov theorem
\cite{Bom,Vin} gives a $B_0=B_0(A)$ for which
\begin{equation}\label{bv}
 \sum_{r\le X^{1/2}L^{-B_0}}\tau(r)E(r)\ll_A X L^{-A}.
\end{equation}
Here $\tau$ is the ordinary divisor function. To deduce this form
apply the usual theorem without $\tau$ with a larger saving, then
Cauchy--Schwarz. The trivial count in a progression gives
$E(r)\ll X/\varphi(r)$ in this range, and
$\sum_{r\le X}\tau(r)^2/\varphi(r)\ll L^4$ by the Euler product,
whose local factor is $1+4/p+O(p^{-2})$.

\begin{lemma}\label{short}
Given $A>0$ there exists $B>0$ such that for
$2/5\le b\le b_0=1/2-B(\log L)/L$,
\begin{align*}
 \sum_{n\in\B_X} K_b(n)&=H/b+O_A(XL^{-A}),\\
 \sum_{n\in\B_X} V_b(n)&=2H/b+\kappa J/b^2+O_A(XL^{-A}).
\end{align*}
\end{lemma}
\begin{proof}
Use $\mu^2(n)=\sum_{e^2\mid n}\mu(e)$ and restrict $e\le L^C$.
The omitted terms are supported on $O(XL^{-C})$ integers, by
summing $X/e^2$, and the absolute cost per integer is at most
$\tau(n)^2$. Since $\sum_{n\le X}\tau(n)^4\ll XL^{15}$
by comparison with the $16$-fold divisor function, Cauchy--Schwarz
makes the total $O_A(XL^{-A})$ for $C$ large enough.

For squarefree $d,e$ in the remaining sum let $r=[d,e^2]$.
The congruences $n\equiv1\bmod6$ and $r\mid n$ require $(r,6)=1$
and specify a single reduced class for $n-2$ modulo $6r$.
Indeed the class is $-1$ modulo $6$ and $-2$ modulo $r$.
We allow $d\le (X+1)^b$ to cover the integration interval as
well, so $6r\le12X^{1/2}L^{2C-B}$.
For each $r$, the primes dividing $r$ to exponent two determine
$e$ and the primes of exponent one must divide $d$. This leaves
at most $2^{\omega(e)}\le\tau(6r)$ choices.
The kernel in \eqref{weight} for fixed $d$ is nondecreasing in $n$
and bounded by one. Partial summation and \eqref{bv} therefore
give an error $O_A(XL^{-A})$ on taking $B>B_0(A)+2C+1$.
One-sided limits handle the open endpoints.

Extending the $e$ sum in the main term to infinity is permissible
after increasing $C$ if needed. In fact for squarefree $e$,
\[
 \sum_{\substack{d\le X\\ \mu^2(d)=1}}\frac{1}{\varphi([d,e^2])}
 \le\frac{\tau(e)}{\varphi(e^2)}
              \sum_{a\le X}\frac1{\varphi(a)}
 \ll L\,\frac{\tau(e)^2}{e^2}.
\]
Here $d$ is the product of a divisor of $e$ and an integer coprime
to $e$. The last series in $e$ has tail $O(L^{-C/2})$ after
removing the factor $L$. We obtain, to the prescribed accuracy,
\begin{equation}\label{mainint}
 \int_{X/2}^X\sum_{d\ge1}a_d
      \left(1-\frac{\log d}{b\log(t+1)}\right)_+^j
             \frac{\dd t}{\log(t-1)},
 \qquad
 a_d=\frac{\mu(d)}2
       \sum_{\substack{e\ge1\\(de,6)=1}}
                    \frac{\mu(e)}{\varphi([d,e^2])}.
\end{equation}
The factor $1/2$ comes from $\varphi(6)$.

For $\Re s>0$ the Dirichlet series of $a_d$ is
\begin{equation}\label{dirichlet}
 D(s)=\frac12\prod_{p\ge5}
     \left(1-\frac1{p(p-1)}-\frac{p^{-s}}p\right)
       =\frac{F(s)}{\zeta(1+s)}.
\end{equation}
The series for $F$ is absolutely convergent in $\Re s\ge-1/4$,
since at $p\ge5$ its local factor is
$1-1/(p(p-1)(1-p^{-1-s}))$.
Thus $D(0)=0$ and
\[
 D'(0)=F(0)=\frac12(1-1/2)^{-1}(1-1/3)^{-1}
                  \prod_{p\ge5}\left(1-\frac1{(p-1)^2}\right)=2C_2 .
\]

The Laurent expansion of $\zeta$ at one gives
$D''(0)=2F'(0)-2\gamma F(0)=\kappa$. Indeed, the logarithmic
derivatives of the inverse factors for $2,3$ contribute
$-\log 2-(\log 3)/2$ to $F'(0)/F(0)$, and each factor for
$p\ge5$ contributes $\log p/(p(p-1)(p-2))$.

For clarity, the moments $\sum_d a_d(\log d)^i$ for $0\le i\le2$
converge in their natural order to $(-1)^iD^{(i)}(0)$, with tails
$O_{A}((\log y)^{-A})$ beyond $d=y$ for every $A$.
Indeed, write $F(s)=\sum f(l)l^{-s}$ and convolve $f(l)$ with
$\mu(m)/m$. The prime number theorem gives
$\sum_{m>z}\mu(m)(\log m)^i/m\ll_{i,A}(\log z)^{-A}$ for $z\ge2$,
by partial summation. Split at $l=\sqrt y$ and expand
$(\log l+\log m)^i$. For smaller $l$ use this tail at $z=y/l$.
For larger $l$ the partial sums in $m$ are uniformly bounded and
$\sum_l|f(l)|l^{1/4}<\infty$. This proves the assertion, with the
values identified by taking $s\downarrow0$.

We can consequently replace the cutoff polynomial in \eqref{mainint}
by the same polynomial without its positive part at a cost
$O_A(XL^{-A})$, since $(t+1)^b\gg X^{2/5}$.
The constant term vanishes, the linear term contributes
$jD'(0)/(b\log(t+1))$, and the quadratic term for $j=2$ is
$\kappa/(b^2\log^2(t+1))$. Integration proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Write $S_K(b)$ and $S_V(b)$ for the two sums. Choose
$\sigma<\sigma'<\sigma_1<3/2-\sqrt2$ and use Lemma~\ref{short}
with $A=5$. For $b>b_0$ put $t=B(\log L)/L$.
By \eqref{change}, $S_K(b)-S_K(b_0)=O(Ht^{\sigma_1})$.
Since $1/b-1/b_0=O(t)$, we obtain
$S_K(b)=H/b+O_\sigma(HL^{-\sigma'})$ throughout the range.
For the second weight the derivative identity at the end of
the proof of Theorem~\ref{continuity} gives
\[
 \frac{\dd}{\dd b}\big(b^2 S_V(b)-2Hb\big)=2b(S_K(b)-H/b).
\]
The expression being differentiated equals $\kappa J+O(XL^{-5})$
at $b_0$. Integration from $b_0$ to $b>b_0$ adds
$O_\sigma(HtL^{-\sigma'})=O_\sigma(HL^{-1-\sigma})$.
Dividing by $b^2$ proves \eqref{average}.
\end{proof}

\section{The composite terms at the endpoint}\label{twins}

Let $T_X$ be the number of $n$ with $X/2<n-1<X$ such that both
$n-2$ and $n$ are prime. For large $X$ such $n$ automatically lie
in $\B_X$. Write $x_1\le\cdots\le x_k$ for the logarithms of
the prime factors of $n\in\I_X$ divided by $\log n$.
For $k=2$, direct calculation gives
$K=2x_1$ and $V=4x_1(1-x_1)$.
At $b=1/2$ the two terms in \eqref{comp} cancel for $K$ when
$k\ge3$ is odd, and for $V$ when $k\ge4$ is even.
They both vanish if $x_k\ge1/2$ and $k\ge j+2$.

For $k=4$ we have
\begin{equation}\label{four}
 K=-4\max(0,\min(x_1,1/2-x_4)).
\end{equation}
It suffices to take $x_4<1/2$. In \eqref{comp} only the triple
and possibly the pair $\{2,3\}$ can contribute, since
$x_1+x_3\le x_2+x_4$.
This gives $4((1/2-x_1-x_4)_+-(1/2-x_4))$, proving \eqref{four}.

\begin{corollary}\label{decomp}
With the convention that all sums below are over $n\in\B_X$ and
$k=\omega(n)$, one has
\begin{align*}
 T_X={}&2H-\sum_{k=2}2x_1+
        4\sum_{k=4}\max(0,\min(x_1,1/2-x_4))\\
       &-\sum_{\substack{k\ge6,\ k\ {\rm even}\\x_k<1/2}}K(n)
          +O_\sigma(HL^{-\sigma}),\\
 T_X={}&4H+4\kappa J-\sum_{k=2}4x_1(1-x_1)
          -\sum_{\substack{k\ge3,\ k\ {\rm odd}}}V(n)
          +O_\sigma(HL^{-1-\sigma}).
\end{align*}
In either formula the absolute contribution of $k\ge K_0$ for $K_0\ge 2$ is
$O(H\rho^{-K_0})$ for some fixed $\rho>1$.
\end{corollary}

\begin{proof}
Separate the $k=1$ terms in Theorem~\ref{main} and use the
identities above. The last statement follows from \eqref{small}
with $u=1$.
\end{proof}

For example, the value of $K$ at the equal logarithmic proportions
$x_i=1/8$ is $1-8(3/4)+28(1/2)-56(1/4)=-5$.
For six equal proportions it is $1-6(2/3)+15(1/3)=2$.
These are evaluations of continuous kernels on the factor simplices.
They illustrate why the last sum in the first formula requires
control even after the parity cancellation.

\begin{corollary}\label{rough}
There are absolute constants $\delta,c>0$ such that, for all
sufficiently large $X$ and each $2/5\le b\le1/2$, at least $cH$
composite members $n$ of $\B_X$ satisfy
\[
 P^-(n)>X^\delta,\qquad V_b(n)-K_b(n)\ge c.
\]
\end{corollary}
\begin{proof}
Put $W=V_b-K_b$. On primes $W=0$, so Theorem~\ref{main} gives
\[
 \sum_{\substack{n\in\B_X\\n\ {\rm composite}}}W(n)
   =H/b+O_\sigma(HL^{-\sigma}).
\]
By \eqref{small} choose a fixed small $\delta>0$ so that terms
with $P^-(n)\le X^\delta$ cost at most $H/2$ in absolute value.
The remaining sum exceeds $H$ for large $X$.

There are at most $C_\delta H$ remaining integers. Indeed, write
$n=aq$ with $q=P^+(n)>X^\delta$. For each $a$ with a nonempty
range, Lemma~\ref{two} bounds the number of $q$ by
$O_\delta(HR(a)/a)$ since $X/a>X^\delta$. The sum of $R(a)/a$
is at most $\prod_{X^\delta<p\le X}(1+R(p)/p)\ll_\delta1$ by
squarefreeness and Mertens' theorem. Terms with $W<1/(2C_\delta)$
therefore contribute at most $H/2$. The others have sum at least
$H/2$ and sum of squares $O(H)$ by \eqref{small} at $u=1$.
Cauchy--Schwarz gives the assertion.
\end{proof}

\section{Quadratic moments on the integer set}\label{simplex}

Compare the two measures
\[
 P_X(f)=\frac1H\sum_{n\in\B_X}f(n),\qquad
 M_X(f)=\frac{4C_2}{H}\sum_{n\in\I_X}\frac{f(n)}{\log(n-2)}.
\]
The following second moment calculation concerns $M_X$.
Theorem~\ref{continuity} bounds the corresponding moments for $P_X$.

For $k\ge2$ let $\nu_k$ be the measure
\[
 \frac{\dd x_1\cdots\dd x_{k-1}}{k!\,x_1\cdots x_k},
 \qquad x_i>0,\quad x_k=1-\sum_{i<k}x_i>0 .
\]
Use unit mass at $x_1=1$ for $\nu_1$ and write $\nu$ for the
measure on the disjoint union of the simplices.
For a function $g$ on $[0,1]$ write
\[
 \T g(x)=\sum_{S\subseteq\{1,\ldots,k\}}(-1)^{|S|}
                       g\left(\sum_{i\in S}x_i\right).
\]
At the factor proportions of a squarefree integer this equals the
divisor sum with kernel $g$.

\begin{lemma}\label{isometry}
For absolutely continuous real $g,f$ with derivatives in
$L^2[0,1]$,
\[
 \int \T g\,\T f\,\dd\nu=\int_0^1 g'(v)f'(v)\,\dd v.
\]
\end{lemma}
\begin{proof}
Constants are annihilated. For $g(v)=v^a$, $f(v)=v^b$ with
positive integral exponents, the alternating sum in $k$ variables
retains precisely the monomials using every variable, with sign
$(-1)^k$. Integrating their products by the Dirichlet integral gives
\[
 \int \T g\,\T f\,\dd\nu
 =\frac{a!b!}{(a+b-1)!}[z^aw^b]
 \left(\exp\left\{\sum_{i,j\ge1}
      \frac{(i+j-1)!}{i!j!}z^iw^j\right\}-1\right).
\]
Indeed exponents $i,j$ at each coordinate give the factor
$(i+j-1)!$ in the numerator of the integral, and $1/k!$ comes
from $\nu_k$. The series in braces is
$\log((1-z)(1-w)/(1-z-w))$. Hence the coefficient is that in
$zw/(1-z-w)$, giving $ab/(a+b-1)$ as required.

Approximate each derivative in $L^2$ by polynomials and integrate
with the prescribed initial value. The approximants converge
uniformly on $[0,1]$, so their images converge pointwise on every
simplex. The polynomial identity gives convergence in
$L^2(\nu)$ and identifies the limit by a subsequence.
\end{proof}

\begin{proposition}\label{gram}
As $X\to\infty$,
\[
 M_X(K)\to2,\qquad M_X(V)\to4,\qquad
 \begin{pmatrix} M_X(K^2)&M_X(KV)\\ M_X(KV)&M_X(V^2)\end{pmatrix}
 \longrightarrow
 \begin{pmatrix}2&2\\2&8/3\end{pmatrix}.
\]
\end{proposition}
\begin{proof}
For the first moments repeat the computation of Lemma~\ref{short}
with $b=1/2$ and count integers in a class modulo $6[d,e^2]$.
Partial summation now costs $O(1)$ per pair $d,e$, a total
$O(\sqrt X L^C)$. The factor $1/\log(n-2)$ may first be replaced
by $1/L$ at cost $O(1/L)$ after normalization, by \eqref{small}.
In place of \eqref{dirichlet} the series is
\[
 \frac16\prod_{p\ge5}(1-p^{-2})(1-p^{-s}/(p+1)).
\]
Factoring out $1/\zeta(1+s)$ again leaves an absolutely convergent
series on $\Re s\ge-1/4$. The derivative at zero is $1/2$, since each local factor
in the displayed product is $1-1/p$ at zero and the primes $2,3$ are absent. Thus the two
unweighted sums over $\I_X$ are asymptotic to $X/(2L)$ and $X/L$,
respectively, giving the stated means.

For fixed $\epsilon>0$, on the region $\min x_i\ge\epsilon$
the measure $M_X$ of the logarithmic proportions converges to $\nu$
against bounded symmetric continuous functions, treating the single
prime separately. Indeed, for $k\ge2$ sum over ordered prime factors
and divide by $k!$. Fix the first $k-1$ factors of product $a$.
The last prime lies in a prescribed reduced class modulo $6$ and
in an interval with endpoints $(X/2+1)/a$ and $(X+1)/a$.
Write $y_i=\log p_i/L$ for $i<k$ and $y_k=1-\log a/L$.
On $y_k\ge\epsilon/2$ the prime number theorem modulo $6$ gives
$(1+o(1))X/(4aL y_k)$ choices uniformly.
Excluding repeats with the last prime costs at most $k-1$ choices.
The other repeated factors have negligible reciprocal mass by
$\sum_{p\ge X^{\epsilon/2}}p^{-2}=o(1)$. The $x_i$ differ from
$y_i$ by $O(1/L)$, and Mertens' formula turns the other reciprocal
prime sums into $\prod_{i<k}\dd y_i/y_i$.
The cutoff boundaries have measure zero and can be enclosed in
arbitrarily thin fixed strips before taking the limit.
Since $4C_2/(HL)\sim4L/X$, this gives precisely $\nu_k$.
The prime number theorem modulo $6$ gives limiting mass one for $k=1$.

Only finitely many $k$ occur after this restriction. The omitted
part is $O(\epsilon^{\sigma_2})$ for the squares by \eqref{small},
since $\min x_i<\epsilon$ implies $P^-(n)\le X^\epsilon$.
The product is bounded by half the sum of squares.
We may therefore let $\epsilon$ decrease to zero.
Apply Lemma~\ref{isometry} to $(1-2v)_+$ and $(1-2v)_+^2$ and
integrate their derivatives to obtain the matrix.
\end{proof}

\subsection*{A discrepancy on composites}
On the composite members of $\I_X$ let $z=\max(-1,K)$.
Round $z$ toward zero to multiples of $L^{-2}$ and partition these
integers into classes $I$ of equal rounded value. Define
\[
 \mathcal D_X=\sum_I\frac{(P_X(I)-M_X(I))^2}{M_X(I)},
\]
where the measures are applied to the indicator of a nonempty class.

\begin{proposition}\label{mass}
Let $\mathcal C_X$ consist of the composite members of $\I_X$. Put
\[
 \alpha=\frac{1}{4C_2}\prod_{p\ge5}\left(1-\frac1{p(p-1)}\right),
 \qquad
 \beta=\frac13\prod_{p\ge5}(1-p^{-2})=\frac3{\pi^2}.
\]
For every partition of $\mathcal C_X$ into nonempty classes,
\[
 \mathcal D_X\ge
 \left(\frac{(\alpha-\beta)^2}{\beta}+o(1)\right)L,
 \qquad \alpha>\beta.
\]
\end{proposition}
\begin{proof}
In the squarefree expansion in Lemma~\ref{short} take the single
divisor $d=1$ with weight one. The same truncation and progression
estimate give
\[
 \#\B_X\sim\frac{X}{4L}\prod_{p\ge5}\left(1-\frac1{p(p-1)}\right).
\]
Indeed each $e$ coprime to $6$ contributes a progression of density
$1/(2\varphi(e^2))$ among primes. Counting integers instead gives
$\#\I_X\sim(X/12)\prod_{p\ge5}(1-p^{-2})$, since the corresponding
density is $1/(6e^2)$. The prime members have bounded mass under
$P_X$ by Lemma~\ref{two} with $a=1$, and under $M_X$ by the prime
number theorem. Thus
\[
 P_X(\mathcal C_X)\sim\alpha L,\qquad
 M_X(\mathcal C_X)\sim\beta L,\qquad
 \frac{\alpha}{\beta}=\prod_{p\ge5}
 \left(1+\frac{1}{(p-2)(p+1)}\right)>1.
\]
Cauchy--Schwarz gives $\mathcal D_X M_X(\mathcal C_X)\ge
(P_X(\mathcal C_X)-M_X(\mathcal C_X))^2$.
\end{proof}

For the partition by rounded values, write $z_I$ for the common
rounded value in class $I$. Restrict the real test coefficients
in the quadratic variational formula by setting
\begin{equation}\label{restricted}
 \mathcal E_X=\sup_{|a_I|\le |z_I|}
 \sum_I\left(2a_I(P_X(I)-M_X(I))-a_I^2 M_X(I)\right).
\end{equation}
The choice $a_I=0$ and completion of squares give
$0\le\mathcal E_X\le\mathcal D_X$. Since $|z_I|\le |K(n)|$ for
$n\in I$, we also have
\[
 \mathcal E_X\le 2P_X(|K|)+2M_X(|K|)\ll 1
\]
by \eqref{small} at $u=1$ for both sets. The restriction suppresses
the contribution from classes near zero.

\begin{corollary}\label{disc}
One has $\mathcal E_X+2T_X/H\ge 1.000049-o(1)$.
\end{corollary}
\begin{proof}
In this proof restrict both measures to composites, writing
$\Delta=P_X-M_X$ for the restricted difference. By
Theorem~\ref{main}, Proposition~\ref{gram} and the limiting prime
mass one for $M_X$,
\[
 \Delta(K)=1-T_X/H+o(1),\qquad M_X(K^2)=1+o(1).
\]
Choosing $a_I=z_I$ in \eqref{restricted} gives
$\mathcal E_X\ge2\Delta(z)-M_X(z^2)-o(1)$.
The rounding error is $o(1)$ by \eqref{small} and the $O(L)$
bounds for the total masses, the latter by the prime number theorem.
On $K<-1$ the gain over $2\Delta(K)-M_X(K^2)$ is
$2P_X(z-K)+M_X((z-K)^2)$, which is at least its second term.

For a lower bound on this term use $\nu_8$ near $x_i=1/8$.
Put $y_i=x_i-1/8$, $r^2=\sum_i y_i^2$ and $a=4/\sqrt{1400}$.
On $r\le a$ all coordinates are positive and pair sums are below
$1/2$. Using the full affine function through triples gives $-5$.
Truncating at a triple and including its complementary five-element
set can only decrease this value. For the four-element sets $S$,
write $y_S=\sum_{i\in S}y_i$. Their contribution is
$\sum_{|S|=4}|y_S|$, by complementary pairing. Since
$\sum_{|S|=4}y_S^2=20r^2$ by expansion and $\sum_i y_i=0$,
we have $K\le-5+\sqrt{1400}\,r$ on this ball.
The product of the $x_i$ is at most $8^{-8}$. The volume element
$\dd x_1\cdots\dd x_7$ equals Euclidean volume on the hyperplane
divided by $\sqrt8$. Restricted convergence from the preceding proof
and radial integration give
\[
 \liminf_{X\to\infty}M_X((z-K)^2)\ge
 \frac{8^8}{8!\sqrt8}\,\frac{16\pi^3}{105}\,a^7\,\frac{32}{8\cdot9}
 >0.000049.
\]
Here $16\pi^3/105$ is the unit ball volume in dimension seven
and $7\int_0^1 16(1-v)^2v^6\,\dd v=32/(8\cdot9)$.
This proves the claimed inequality.
\end{proof}

A bound $\mathcal E_X\le1.000049-\eta$ for a fixed $\eta>0$
along an unbounded sequence would imply $T_X/H\ge\eta/2-o(1)$
on that sequence. The estimate $\mathcal E_X\ll1$ supplies no such
constant. Proposition~\ref{mass} rules out any fixed upper bound
for $\mathcal D_X$. The argument yields no positive lower bound
for $T_X$.

\newpage
\paragraph{Finite checks.}
The script \texttt{anc/check.py} tests the subset identities, the
local factors of \eqref{dirichlet}, the simplex integral and the
composite decompositions on finite samples. The script
\texttt{anc/check\_balance.py} checks the derivative identity,
the local factors in Proposition~\ref{mass} and the discrepancy
inequalities on finite examples. The outputs are included in
\texttt{anc/}. The analytic estimates are independent of these tests.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on moving divisor cutoffs and their relation to prime pairs as part of the series Complex Geometry of Integers.

OpenAI's ChatGPT and Codex assisted with mathematical arguments, finite checks and preparation of the English manuscript. This included deriving the secondary term, estimating the contribution from composites with large least prime factor, and identifying the difference in total mass that motivates the restriction in (6.1). AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}